\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{microtype,booktabs,needspace}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{173955}
\definecolor{rust}{HTML}{9A4224}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\DeclareFieldFormat{eprint:arxiv}{\mbox{\href{https://arxiv.org/abs/#1}{arXiv\addcolon\space\nolinkurl{#1}}}}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Counterexamples to homotopical pasting for positive polygraphs},
            pdfauthor={Zhenyu Sun},
            pdfkeywords={positive polygraphs, pasting diagrams, higher categories, Segal spaces}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\NN}{\mathrm N}
\newcommand{\BK}{\mathrm B}
\newcommand{\op}{\mathrm{op}}
\newcommand{\MM}{\operatorname{Map}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\subd}{\mathcal R}
\newcommand{\eps}{\varepsilon}
\newcommand{\bim}{\mathbf m}
\newcommand{\one}{\mathbf 1}
\newcommand{\comp}[1]{\mathbin{\#_{#1}}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\cofib}{\operatorname{cofib}}

\title{Counterexamples to homotopical pasting\\for positive polygraphs}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For every $n\geq3$ we construct a finite positive $n$-polygraph with two top generators for which homotopical pasting fails. The homotopy pushout has contractible groupoidification, whereas the strict pushout has classifying space $S^{2n-1}$.

For positive polygraphs, pasting holds precisely when every new composite has a contractible space of proper rectangular presentations. For targets with $t$-truncated top cell spaces over fixed boundaries, the criterion is contractibility after $t$-truncation. In dimension four we exhibit obstructions even when each attaching side is a product of two three-generators. For a class of arrays the only obstructions are crossings and directed cycles of local orders. A crossing gives a circle of proper presentations. A cyclic perimeter of length $2r$ gives a homotopy cofiber $S^{2r+3}$ after groupoidification.

\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage
\section{Introduction}

A free strict category can be built by attaching its generating globes one dimension at a time. Does the same construction give a homotopy pushout in higher categories? We give a counterexample in dimension three, even when the source and target of every generator have the largest possible dimension. In the first example two generators overlap on a wire that both leave unchanged. A second obstruction occurs in dimension four, where all generating sides can be formed without whiskering.

Let $P$ be a polygraph with set $P_j$ of $j$-generators, and write $C_j=F(P_{\leq j})$ for the free strict category on its $j$-skeleton. The \emph{actual dimension} of a cell is its dimension after stripping off iterated identities. We call $P$ \emph{positive} if both sides of each $j$-generator, $j>0$, have actual dimension $j-1$~\cite[Definition 2.2.4]{Henry}. In particular a whiskered nonidentity can meet this condition. We write $a\comp i b$ for composition at level $i$, with $a$ first, and use lower-dimensional cells for their iterated identities.

Let $G^j$ be the walking $j$-arrow and $\partial G^j$ its boundary, the parallel pair of $(j-1)$-arrows with their common boundary. Put $\partial G^0=\varnothing$ and $C_{-1}=\varnothing$. The comparison in $\Cat_{(\infty,j)}$ is
\begin{equation}\label{eq:question}
 C_{j-1}\amalg^{h}_{\coprod_{e\in P_j}\partial G^j}
                       \coprod_{e\in P_j}G^j
     \longrightarrow C_j\,.
\end{equation}
For a \emph{partial attachment} take the coproducts over the selected generators and include all remaining $j$-generators in the starting category. We call $P$ a \emph{homotopy polygraph} if the full comparisons are equivalences at every stage. The test is unchanged in a higher ambient dimension, since the fully faithful inclusion has the higher core as right adjoint and hence preserves colimits.

Campion~\cite[abstract and Theorem B]{Campion} attributes the question for nonunital computads to Henry and proves the pasting theorem for torsion-free complexes. Chanavat~\cite[Definition 3.10, Corollaries 3.38--3.39 and Comment 3.40]{Chanavat} proves pasting for regular three-dimensional and positive two-dimensional polygraphs and discusses the proposed extension to all regular or even all positive polygraphs. These results are formulated for flagged categories and imply the corresponding statements after completion. Our examples fail even after completion. They concern the positive case and leave the regular case undecided.

\begin{theorem}\label{th:first}
For each $n\geq3$ there is a finite positive $n$-polygraph with two $n$-generators for which the groupoidification of~\eqref{eq:question} at $j=n$ is, up to equivalence,
\begin{equation*}
 *\longrightarrow S^{2n-1}\,.
\end{equation*}
The same holds when the second generator is attached to the strict category already containing the first.
\end{theorem}

Section~\ref{sec:sphere} computes the strict category and its classifying space directly. For $n=3$ the unchanged wire excludes the example from the pasting theorem for full two-dimensional sides~\cite[Theorem 1.3]{Sun}. To study examples without such a wire, Section~\ref{sec:criterion} describes the obstruction for each new composite arrow. Section~\ref{sec:trunc} gives the truncated criterion, which we apply to the first example in Remark~\ref{rem:overlap}.

\begin{theorem}\label{th:cross}
There is a finite positive $4$-polygraph with generator counts $(3,6,8,8,2)$ whose four-generators have level-zero products of two three-generators on both sides. Its comparison fails even for tests by $(\infty,5)$-categories with invertible five-arrows and $0$-truncated five-cell spaces over fixed boundaries. The homotopy cofiber of the comparison after groupoidification is $S^6$.
\end{theorem}

The two four-generators in Theorem~\ref{th:cross} pair positions in opposite orders in two columns. A second family replaces the crossing by a cyclic order and produces extra homology in arbitrarily high degrees.

\begin{theorem}\label{th:second}
For every $r\geq2$ there is a positive $4$-polygraph on three objects with $2r$ four-generators. Each side of every positive-dimensional generator is a generator or a binary product of generators of the same dimension. The lower skeleton is a homotopy polygraph, and deleting any nonempty set of four-generators gives a homotopy polygraph. With every generator present the comparison after groupoidification has homotopy cofiber $S^{2r+3}$, and
\begin{equation*}
 H_{2r+3}(\BK C_4;\mathbb Z)\cong\mathbb Z\,.
\end{equation*}
For arbitrary local orders in the two-column perimeter construction, the comparison fails precisely when those orders orient the whole perimeter cyclically.
\end{theorem}

The order criterion in Section~\ref{sec:array} (Theorem~\ref{th:grid}) treats both families by describing the possible cuts of an array. Section~\ref{sec:check} gives independent Euler characteristic calculations for the two smallest examples. Section~\ref{sec:scope} explains how the obstructions bear on the choice of labels in a weak-unit construction.

\section{Two globes with overlapping supports}\label{sec:sphere}

The first example can be detected after inverting all arrows. We compute the resulting space by taking the nerve one direction at a time.

For a strict $n$-category $C$, the iterated nerve $\NN C$ in outer degree $m$ is
\begin{equation*}
 \coprod_{x_0,\ldots,x_m}\ \prod_{i=1}^m \NN C(x_{i-1},x_i)\,.
\end{equation*}
The recursion starts with the underlying set of a $0$-category. We use the model of $(\infty,n)$-categories by complete $n$-fold Segal spaces~\cite[Definition 14.1 and Theorem 14.6]{BSP}. For a gaunt strict category, the discrete iterated nerve is already complete. Free strict categories on polygraphs are gaunt. Indeed, in each dimension $k$ the number of occurrences of $k$-generators in a~$k$-arrow is additive under composition. An invertible $k$-arrow has count zero, so it is an identity.

Write $\BK C=|\NN C|$ for total realization. For a space $T$, the derived mapping space from $\BK C$ to $T$ is equivalent to that from $\NN C$ to the constant diagram at $T$. Such diagrams are complete and globular and satisfy the Segal conditions. Thus realization computes groupoidification, a left adjoint, and takes homotopy pushouts to homotopy pushouts of spaces. It also inverts Segal equivalences before completion. Ara and Maltsiniotis~\cite[Corollary 5.5 and Theorem 5.6]{AM} compare the resulting homotopy type with that of the cellular nerve.

The strict suspension $\Sigma X$ has two objects, forward hom $X$, terminal endomorphism categories and empty reverse hom. Its bar construction gives the unreduced suspension of $\BK X$. Applying this to the globes and their boundaries gives
\begin{equation*}
  (\BK G^k,\BK\partial G^k)\simeq (D^k,S^{k-1})\qquad(k\geq1)\,.
\end{equation*}

\subsection{The shared wire}

Put $d=n-1\geq2$, $D=G^d$ and $U=\partial G^d$. Subscripts $L$ and $R$ distinguish two copies. On the objects $0,1,2,3$ take consecutive homs $U_L,*,U_R$ and compose freely. Write $y$ for the unique arrow from $1$ to $2$. In the hom from $0$ to $2$ fill $U_L\times *$ by $D_L$, and in the hom from $1$ to $3$ fill $*\times U_R$ by $D_R$. The two added $n$-generators are $A$ and $B$. Their boundaries have the required dimension because whiskering with $y$ preserves the dimension of each side.

For $n=3$ the generators in positive dimensions are
\begin{equation*}
\begin{array}{ll}
1& x_0,x_1:0\to1,\quad y:1\to2,\quad z_0,z_1:2\to3,\\
2& u_0,u_1:x_0\Rightarrow x_1,\quad v_0,v_1:z_0\Rightarrow z_1,\\
3& A:u_0\comp0 y\ \Longrightarrow\ u_1\comp0 y,\quad
 B:y\comp0 v_0\ \Longrightarrow\ y\comp0 v_1.
\end{array}
\end{equation*}
The generators $A$ and $B$ leave the same wire $y$ unchanged. Their supports overlap in the hom from $0$ to $3$.

\subsection{The strict composite}
\begin{lemma}\label{lem:cart}
The canonical map of strict $d$-categories
\begin{equation*}
 (D_L\times U_R)\amalg_{U_L\times U_R}(U_L\times D_R)
             \longrightarrow D_L\times D_R
\end{equation*}
is an isomorphism for $d\geq2$.
\end{lemma}
\begin{proof}
Write $A,B$ also for the top arrows in the two $d$-globes. The two pieces cover every cell of the product except $(A,B)$. To define an inverse, consider the following candidates in the pushout for $0\leq i<d$, where $s_i,t_i$ denote the $i$-source and $i$-target.
\begin{equation*}
 X_i^+=(A,s_iB)\comp i(t_iA,B),\qquad
 X_i^-=(s_iA,B)\comp i(A,t_iB)\,.
\end{equation*}
For $i<j$, expand the two factors of $X_i^+$ by $j$-units to obtain
\begin{equation*}
 \big((A,s_iB)\comp j(t_jA,s_iB)\big)\comp i
 \big((t_iA,s_jB)\comp j(t_iA,B)\big)\,.
\end{equation*}
Interchanging levels $i$ and $j$ gives $X_j^+$. Indeed, the first row composes in $D_L\times U_R$ to give $(A,s_jB)$ and the second in $U_L\times D_R$ to give $(t_jA,B)$. If we insert the $j$-units on the opposite sides, the rows then give $(s_jA,B)$ and $(A,t_jB)$. Hence $X_i^+=X_j^+=X_j^-$. Exchanging coordinates gives the same equalities for $X_i^-$. Since $d\geq2$, all candidates agree.

Send $(A,B)$ to this common value and use the structural maps on the other cells. This assignment respects the faces of $(A,B)$ by the formulas for $X_i^\pm$. Every nontrivial factorization of $(A,B)$ separates the two indecomposable entries in one of the displayed orders. Any product with $(A,B)$ as a factor just inserts a unit. If a product belongs to one piece, both factors belong to that piece, by the generator counts in the two coordinates. The assignment therefore defines a strict functor inverse to the stated map.
\end{proof}

Let $C$ denote the strict category presented above. Its forward homs are
\begin{equation}\label{eq:homs}
\begin{array}{c|cccccc}
ij&01&12&23&02&13&03\\ \hline
 C(i,j)&U_L&*&U_R&D_L&D_R&D_L\times D_R.
\end{array}
\end{equation}
Composition into $C(0,3)$ is given by the two inclusions in Lemma~\ref{lem:cart}. To check freeness, assign images of the generating cells in a strict target, respecting the specified boundaries. This determines functors on the first five homs. The two resulting functors into the target hom between the images of $0$ and $3$ agree on $U_L\times U_R$ by associativity. Lemma~\ref{lem:cart} supplies the unique common extension, as required. Omitting $B$ replaces $D_R$ by $U_R$ in~\eqref{eq:homs}, and omitting $A$ replaces $D_L$ by $U_L$.

\subsection{The two classifying spaces}

\begin{proof}[Proof of Theorem~\ref{th:first}]
Realize the inner $d$ directions first. Realization preserves finite products, so the remaining simplicial space is the bar construction of a space-enriched category. Every hom crossing from $\{0,1\}$ to $\{2,3\}$ is contractible. Replacing these homs by points gives a levelwise equivalence of bars. The resulting realization is the join of the two bars on the respective sides. In fact, a chain meeting both sides is a chain on the left followed by a chain on the right with a unique intervening label. The sum of the barycentric coordinates on the left is the join parameter. Consequently,
\begin{equation*}
                \BK C\simeq \Sigma\BK U_L * \Sigma\BK U_R
                       \simeq S^d*S^d\simeq S^{2d+1}\,.
\end{equation*}

Before the attachment, every hom between nonconsecutive objects is a product of consecutive homs. The bar retracts onto the union of the three consecutive bars. To construct the retraction, insert each skipped vertex with weight zero and split the associated label into its unique consecutive labels. For barycentric weights $(t_i)$ let $b=\sum_i i t_i$. Interpolate linearly to the unique distribution of mean $b$ supported on $\lfloor b\rfloor,\lceil b\rceil$. This deformation stays in the span of the original support and fixes chains on consecutive pairs. At a face, any labels lost at the ends remain outside that span. The formulas therefore descend to the realization.

The result is a pair of $d$-spheres joined by an interval. The attaching map for $A$ is homotopic to the inclusion of the left sphere. The triangle $012$ slides the endpoint at $2$ back to $1$ along $y$. The triangle $123$ similarly identifies the attaching map for $B$ with the right sphere inclusion. Coning off both spheres gives a contractible space.

For the last attachment alone, start with the category containing $A$ but lacking $B$. After inner realization, collapse the $02$ hom to a point and project the $03$ hom onto its right factor. These maps respect composition and again induce a levelwise equivalence of bars. Sending $0,1$ to $2$ now retracts the enriched category onto its full subcategory on $2,3$. The unique arrows to $2$ and the identity at $3$ give a natural transformation from the identity to the retraction followed by inclusion. Under this retraction the attaching map for $B$ becomes the identity of $\Sigma\BK U_R$. Its homotopy cofiber is contractible.
\end{proof}

\begin{remark}
\normalfont For $n=3$ the six forward hom spaces in~\eqref{eq:homs} have Euler characteristics $(0,1,0,1,1,1)$. Every strictly increasing chain with at least two steps has a factor of Euler characteristic zero. Thus $\chi(\BK C)=4-4=0$, whereas the globular attachment predicts $4-5+4-2=1$.
\end{remark}

\section{Rectangular presentations}\label{sec:criterion}

The calculation in Section~\ref{sec:sphere} detects a failure by passing to spaces. For a general attachment we need a test that retains the individual arrows. Following the use of subdivisions in~\cite{Campion,Chanavat}, we consider all ways of presenting a given arrow in the iterated nerve. In this nerve each cut extends across the entire rectangle in the other directions.

Fix a positive $n$-polygraph, $n\geq1$, and put $X=\NN C_n$. Allow a subset of the $n$-generators to be attached to the category already containing all the others. An $n$-arrow is \emph{new} if it uses at least one of the generators being attached. This condition is independent of the expression for the arrow, since the strict laws preserve the number of occurrences of each top generator.

A \emph{rectangle} of shape $\bim=(m_1,\ldots,m_n)$ is a section $Y_{\bim}\to X$, where $Y_{\bim}=\boxtimes_{i=1}^n\Delta[m_i]$. Its \emph{total} is obtained by selecting both endpoints in each coordinate, using the constant map $[1]\to[0]$ in a zero coordinate. This gives an $n$-arrow, possibly an iterated identity. Direction $i$ in the rectangle corresponds to composition at level $i-1$. A map in $\Delta^n$ is \emph{active} if it preserves both endpoints in every coordinate.

\begin{definition}
For an arrow $a$ of actual dimension $n$, let $\subd^+(a)$ be the category of rectangles with total $a$ that are nondegenerate in every direction. A morphism $u\to v$ is an active coordinatewise injection exhibiting $u$ as a restriction of $v$. The rectangle of shape $\one=(1,\ldots,1)$ is initial. Removing it gives the category $\subd^\circ(a)$ of proper presentations. We write
\begin{equation*}
 D(a)=|N\subd^\circ(a)|
\end{equation*}
for the realization of its ordinary nerve.
\end{definition}

\begin{theorem}[Rectangular criterion]\label{th:criterion}
For a full or partial attachment in a positive $n$-polygraph, the comparison~\eqref{eq:question} is an equivalence if and only if $D(a)$ is contractible for every new $n$-arrow $a$ that is not a generator. Contractibility already implies an equivalence after imposing the Segal conditions alone.
\end{theorem}

We will prove the criterion together with its truncated form. First we filter $X$ by the total of a rectangle. At each step the proper presentations contribute a space $D(a)$ over the unsubdivided arrow. For necessity, we construct a target that detects this space even after all larger totals have been added.

\subsection{Faces and weights}
Write $s_k b,t_k b$ for the two $k$-faces of $b$, both equal to $b$ when its dimension is at most $k$. Let $c_k$ count occurrences of $k$-generators in a~$k$-arrow. Use lexicographic order on the weights
\begin{equation*}
 \wt(b)=\bigl(c_n(b),c_{n-1}(s_{n-1}b),\ldots,c_1(s_1b)\bigr)\,.
\end{equation*}
The actual dimension of a product is the maximum of the dimensions of its factors, by additivity of the count in the highest dimension present. Positivity implies that each $k$-face of an arrow of dimension greater than $k$ has dimension $k$. Indeed, this holds for the generators by descending induction on their faces. Composition below level $k$ adds the two $k$-counts on each side, and composition at or above $k$ retains the exterior faces.

In $b\comp i c$ the weight entries above level $i$ add. If both factors have dimension greater than $i$, each contributes a nonzero vector in those entries, so the product has strictly larger weight than either factor. Otherwise a unit can be deleted. Taking a face never increases the weight, and it decreases it strictly whenever the dimension drops.

A \emph{box} is a product of consecutive intervals of vertices, possibly of width zero. It is \emph{elementary} if all widths are at most one. A \emph{unit box} has all widths one. For a rectangle of positive widths, an $i$-layer is the slab over two consecutive vertices in direction $i$. It is degenerate in that direction precisely when all its unit boxes have dimension less than $i$. In the iterated nerve this means that every $(i-1)$-state repeats across the layer and every higher label there is an identity. Conversely, the strict Segal maps assemble these repetitions into a degenerate layer.

In a nondegenerate rectangle with $n$-dimensional total, each $i$-layer therefore has total of dimension at least $i$. The total of every proper box has strictly smaller weight. In fact, removing an exterior layer while retaining another in the same direction discards a nonunit factor from a product of two nonunits. To restrict a direction to a single vertex, one may first retain an incident layer and then take its face. In directions of width one this face already lowers dimension. Further restrictions cannot increase weight. For an arbitrary map of rectangles the total depends only on its supporting box, the product of the intervals spanned by the images of the coordinate maps.

Active injections preserve nondegeneracy. Each coarser layer contains a fine layer of the same direction, and its dimension is at least that of the fine layer. By the simplicial degeneracy lemma in each direction, every rectangle is uniquely a degeneracy of a nondegenerate rectangle, its \emph{reduction}. Thus if a rectangle of total $a$ is the restriction of a nondegenerate presentation along an active map, the surjective part of the map is the degeneracy of its reduction. The injective part presents the reduction as a coarsening.

For a top generator the reduction can only have shape $\one$. A longer direction would express the generator as a product of two nonunits. One of them would contain that generator, and would have weight at least that of the generator, contradicting strict increase. Hence the presheaf pushout $K$ of the old nerve with the generating globes along their boundaries embeds in $X$. Its sections are exactly the old sections and the rectangles with a new generator as total. Indeed, the interior of each globe contributes just its unique top rectangle and its distinct degeneracies, even if the boundary map identifies faces. The pushout computes a homotopy pushout of presheaves since the boundary inclusions into the globes are monomorphisms. Localizing $K\to X$ therefore gives the comparison in the theorem.

\subsection{The attachment of a total arrow}
For $m>0$ let $E_m\subset\Delta[m]$ be the union of the faces omitting the first or the last vertex. For a shape of positive widths, write $E_{\bim}\subset Y_{\bim}$ for the union of the products obtained by replacing one factor by $E_{m_i}$. Its complement consists precisely of the active maps. If some $m_i\geq2$, then
\begin{equation}\label{eq:outer}
 E_{\bim}\longrightarrow Y_{\bim}
\end{equation}
is a Segal equivalence. In that coordinate, the two shorter strings glued along their common substring recover the whole string by the Segal condition. This remains an equivalence after external product with any presheaf in the other coordinates, by density. The map~\eqref{eq:outer} is the pushout product of this one-coordinate inclusion with the inclusion of the remaining outer faces in the product of the other coordinates. The assertion follows by pushout and two-out-of-three, since all these unions are along monomorphisms.

Starting from $K$, adjoin all missing totals in increasing order of weight. Equal weights can be treated simultaneously, since a restriction either preserves the total or decreases its weight. For one such total $a$, let $L$ be the preceding stage and let $L[a]$ also contain the rectangles of total $a$. Write $\bim(u)$ for the shape of a presentation $u$ and form
\begin{equation}\label{eq:intermediate}
 H=L\amalg^h_{\hocolim_{u\in\subd^\circ(a)}E_{\bim(u)}}
                 \hocolim_{u\in\subd^\circ(a)}Y_{\bim(u)}\,.
\end{equation}
Active injections preserve the omission of endpoints, and all the outer faces in~\eqref{eq:intermediate} map to $L$ by strict decrease of weight. Each proper presentation has some width at least two. Thus $L\to H$ is a Segal equivalence by~\eqref{eq:outer}.

Consider the map $H\to L[a]$ at a fixed test shape. Over a label in $L$ its fibre is contractible, since precisely the maps in the outer faces give old labels. Over a rectangle $x$ of total $a$ its fibre is the nerve, up to realization, of the category of factorizations $x=u\alpha$ through proper presentations, with $\alpha$ active. Indeed, the simplicial replacement for the homotopy colimit of the sets of maps consists of a map to a presentation followed by a chain of refinements. Separating these chains according to their label gives exactly the indicated category of factorizations.

If the reduction of $x$ is proper, it gives an initial factorization by the surjection--injection factorization above. Otherwise $\alpha$ is forced to be the degeneracy of $x$ followed by endpoint selection in $u$. The fibre is then $D(a)$, and restriction between such degeneracies acts by the identity on $D(a)$.

In particular, if $D(a)$ is contractible, then $H\to L[a]$ is an objectwise equivalence. At limit stages the unions are homotopy colimits because the transition maps are monomorphisms. This proves sufficiency in Theorem~\ref{th:criterion}.

We will need the precise attachment when $D(a)$ is not contractible. Put
\begin{equation*}
 J_a=E_{\one}\amalg^h_{E_{\one}\times D(a)}(Y_{\one}\times D(a))\,.
\end{equation*}
There is a homotopy pushout square of presheaves
\begin{equation}\label{eq:exception}
\begin{tikzcd}[column sep=large,row sep=large]
 J_a \arrow[r] \arrow[d] & H \arrow[d]\\
 Y_{\one} \arrow[r,"a"'] & L[a] .
\end{tikzcd}
\end{equation}
The top map uses endpoint selection in each proper presentation. On $E_{\one}\times D(a)$ it factors through $E_{\one}\to L$. Over the outer faces the left map is an equivalence. Each remaining section of $Y_{\one}$ is active and gives a distinct degeneracy of $a$. There the square replaces precisely the fibre $D(a)$ by a point. This proves the pushout assertion objectwise, before imposing globularity.

The pair $(|Y_{\one}|,|E_{\one}|)$ is the $n$-cube with its boundary. The left map in~\eqref{eq:exception} is a pushout product, so its cofiber after realization gives
\begin{equation}\label{eq:cofib}
 \cofib\bigl(|H|\to |L[a]|\bigr)
 \simeq S^n\wedge\cofib\bigl(D(a)_+\longrightarrow S^0\bigr)\,.
\end{equation}
Here the second cofiber is pointed, with $D(a)$ sent to the nonbasepoint. In particular $D(a)\simeq S^q$, $q\geq0$, gives $S^{n+q+1}$.

\subsection{Tests with truncated top cell spaces}\label{sec:trunc}

For an integer $t\geq0$, say that the comparison passes the \emph{$t$-truncated test} if it induces an equivalence of derived mapping spaces into every complete $n$-fold Segal space $Y$ whose spaces of $n$-arrows over fixed parallel $(n-1)$-arrows are $t$-truncated. The space of objects is unrestricted.

\begin{theorem}[Truncated criterion]\label{th:trunc}
The comparison passes the $t$-truncated test if and only if $\tau_{\leq t}D(a)\simeq *$ for each new nongenerating $n$-arrow $a$.
\end{theorem}

\begin{proof}[Proof of sufficiency]
Fix a point of $\MM(E_{\one},Y)$ and write $F$ for the fibre of $\MM(Y_{\one},Y)\to\MM(E_{\one},Y)$ there. This is a fixed-boundary space of top cells. Indeed, decompose $E_{\one}$ into the two end faces in the first direction and the product of the first interval with the boundary in the remaining directions. By globularity the two end faces specify objects $x,y$ up to contractible choice. With these fixed, the remaining restriction is the corresponding boundary restriction in the hom object $Y(x,y)$. Induction ends with the ordinary source and target map. This decomposition uses homotopy pullbacks and so includes the homotopies in the boundary data.

Mapping the left side of~\eqref{eq:exception} into $Y$ gives, over that boundary, the constant-map morphism
\begin{equation*}
 F\longrightarrow\MM(D(a),F)\,.
\end{equation*}
For a~$t$-type $F$ this is an equivalence when $\tau_{\leq t}D(a)\simeq *$, including when $F$ is empty. Thus $H\to L[a]$ passes the test, and so does $L\to H$ by the Segal condition. The filtration proves the assertion.
\end{proof}

\subsection{Detecting an obstruction after further attachments}

\begin{proof}[Proof of necessity in Theorems~\ref{th:criterion} and~\ref{th:trunc}]
Write $\Pi$ for the identity functor on spaces in the first theorem and for $\tau_{\leq t}$ in the second. In either case choose a new nongenerating arrow $a$ of least weight with $\Pi D(a)\not\simeq *$. Let $T\subset X$ consist of the rectangles of strictly smaller weight and those of total $a$. This is a subpresheaf and includes every lower-dimensional section, since $c_n(a)>0$. Set $K_T=K\times_X T$.

Carry out the filtration inside $T$, stopping at the intermediate object~\eqref{eq:intermediate} for $a$. In the factorization
\begin{equation*}
 K_T\xrightarrow{\,i\,}H\xrightarrow{\,p\,}T
\end{equation*}
the map $i$ induces an equivalence on mapping spaces into every permitted test object, by sufficiency at smaller weights and~\eqref{eq:outer}. The only possibly noncontractible fibres of $p$ are the copies of $D(a)$ over the degeneracies of the unsubdivided arrow, including that arrow itself.

\emph{Construction of the test object.}
A presheaf of spaces over a discrete presheaf $T$ is a diagram of fibres on $(\int T)^{\op}$, the opposite of its category of elements. Apply $\Pi$ to this diagram for $H$, obtaining $H_{\Pi}\to T$ and a natural map $\eta:H\to H_{\Pi}$. Right Kan extension along the full inclusion $(\int T)^{\op}\hookrightarrow(\int X)^{\op}$ gives $Z\to X$, restricting to $H_{\Pi}$ over $T$.

Call a box $B$ of $x$ eligible if $x|_B$ lies in $T$. Write $\mathcal B_T(x)$ for the poset of eligible boxes ordered by inclusion. Denote the fibre over a label by a subscript. Then
\begin{equation}\label{eq:kan}
 Z_x\simeq\lim_{B\in\mathcal B_T(x)^{\op}}(H_{\Pi})_{x|_B}\,.
\end{equation}
Indeed, the representable labelled by $x$, pulled back to $T$, is the homotopy union of those boxes. For each test map into the pullback, its supporting box is the least box containing it, and belongs to $\mathcal B_T(x)$ because it has the same total as the test map. This proves the homotopy union formula by evaluation at each shape.

\emph{The Segal conditions.}
On every box in $\mathcal B_T(x)$ the fibre of $H_{\Pi}$ is the limit of its fibres on the elementary subboxes. For smaller weights all the fibres are contractible. If the reduction is a proper presentation of $a$, each elementary box projects into a proper box of that reduction and has smaller weight. If the reduction is the unsubdivided arrow, there is exactly one elementary unit box of total $a$, at the unique jump in each coordinate. The restriction to that box identifies the two copies of $\Pi D(a)$. All the other elementary fibres are contractible. This argument applies directly to $H_{\Pi}$ and requires no interchange of truncation with general limits.

By transitivity of right Kan extension, the limit in~\eqref{eq:kan} can therefore be taken over the elementary boxes belonging to $\mathcal B_T(x)$. On each remaining elementary box the same formula for $Z$ supplies the limit over its eligible proper faces. Inserting these limits again leaves the result unchanged. Thus $Z_x$ is the limit of the fibres of $Z$ on \emph{all} elementary subboxes. Since $X$ is strictly Segal, this is the Segal formula for the product of the spines. It gives the Segal condition in each direction by expanding the other directions into their elementary intervals.

\emph{Globularity and completeness.}
In every degree with a zero coordinate, $Z\to X$ is an equivalence. This gives globularity. With the other indices fixed, an invertible layer in direction $i$ of $X$ is degenerate. Composing it with an inverse gives a unit layer, so every constituent has dimension less than $i$ by the maximum rule. If there is a zero coordinate, the same argument applies up to the first such coordinate and the later directions are constant. Every equivalence in $Z$ projects to such an identity in $X$. The fibres over identity layers and over objects of the corresponding simplicial space are contractible. Each identity fibre contains a degeneracy, so consists entirely of equivalences. This proves completeness.

For $\Pi=\tau_{\le t}$ the limits in~\eqref{eq:kan} are $t$-types. As $X$ is discrete, each degree of $Z$ is then a~$t$-type, hence so are its fixed-boundary top cell spaces. In both cases $Z$ and $X$ are permitted test objects.

\emph{Failure of extension.}
The composite $\eta i$ corresponds by adjunction to a labelling $K\to Z$ over $X$. If $K\to X$ passed the test, this map would extend to a section of $Z\to X$ up to homotopy. Indeed, apply the mapping-space equivalences for $Z$ and $X$ and take fibres over the structure maps to $X$. Restriction of the section gives $s:T\to H_{\Pi}$ over $T$ with $spi\simeq\eta i$. For any $A$ over $T$ we have
\begin{equation*}
 \MM_{/T}(A,H_{\Pi})\simeq\MM_{/X}(A,Z)\,.
\end{equation*}
Applying this to $i$ shows that $sp\simeq\eta$ over $T$, since $i$ passes the test. On the exceptional fibre this factors the unit $D(a)\to \Pi D(a)$ through a point. Applying $\Pi$ again would make the identity of $\Pi D(a)$ factor through a point, contrary to the choice of $a$.

In fact, the labelling $K\to Z$ has no extension even if we drop the requirement that it be over $X$. Composing any extension with $Z\to X$ gives an endomorphism of the discrete strict nerve fixing all generators. Such an endomorphism preserves compositions and identities by the strict Segal maps, hence is the identity by freeness. The extension would already be over $X$.
\end{proof}

\begin{corollary}\label{cor:inherit}
Suppose a subpolygraph is closed under the boundaries of its generators. An obstruction in either criterion persists on adjoining further free generators within the class of positive polygraphs, provided the offending total is still new and nongenerating for the attachment under consideration.
\end{corollary}
\begin{proof}
Include in the support of a term every generator occurring in the term or in the iterated faces of its generators. Associativity, interchange and the identity laws preserve this support. In particular, a unit inserted in a product has support already contained in that of the other factor. A derivation starting in the subpolygraph stays there, and every factor of an old arrow still belongs to it. The same holds for each box in a rectangular presentation of that arrow. Thus both the arrow and its category of presentations are unchanged.
\end{proof}

\begin{remark}\label{rem:overlap}
\normalfont For the example of Section~\ref{sec:sphere}, the only total using both generators is $w=(A,B)$ in the $03$ hom. No outer cut is possible. A cut at $1$ would split the support of $A$, and one at $2$ would split that of $B$. In the remaining $d$ directions a presentation is a pair of degeneracies of the two atomic globes. In each direction the two jumps either coincide or occur in one of two orders. Nondegeneracy leaves no empty layer. A proper presentation therefore chooses a nonempty set of directions and one of two orders in each. Refinement adds choices, so $D(w)$ is the subdivided join of $d$ copies of $S^0$, of type $S^{n-2}$.

A nongenerating total involving only $A$ has the form $(A,u)$ with $u$ in $U_R$. Every presentation admits a functorial refinement inserting the outer cut at $2$, since composition there identifies $D_L\times U_R$ with the corresponding subcategory of the $03$ hom. This insertion preserves the inner layers and is natural under refinement. A cut at $1$ is impossible. The presentations containing the cut at $2$ have an initial object with all inner widths one. The natural maps to the refined rectangles restrict to identities on this subcategory. They exhibit its inclusion as a homotopy equivalence, so the proper presentation space is contractible. The argument for $B$ is symmetric. Thus the full and last single attachments pass the truncated test exactly for $t<n-2$.
\end{remark}

\section{Pasting in four-dimensional arrays}\label{sec:array}

We now require every generating side to be a single generator or a product of two generators of the same dimension. Each four-generator changes a pair of bits. Any two changes commute by interchange. A rectangular cut, however, must assign layers to all changes at once. Crossings and directed cycles can prevent such a cut.

\subsection{The generators and their local orders}
Take $c\geq1$ columns and $r\geq1$ rows. Let $G$ be a simple undirected graph on the positions $v=(i,j)$, with $1\leq i\leq c$ and $1\leq j\leq r$. We allow two kinds of edges. A \emph{vertical} edge joins consecutive rows in one column. A \emph{transverse} edge joins arbitrary rows of two consecutive columns, and is \emph{horizontal} if the row indices agree. At each $v$ choose a total order on its $d_v$ incident edges. We allow $d_v=0$. The polygraph has the following generators.
\begin{enumerate}
\item Take objects $0,\ldots,c$ and one-generators $f_{i,j}:i-1\to i$ for $1\leq i\leq c$ and $0\leq j\leq r$.
\item At $v=(i,j)$ take the two-generators
\begin{equation*}
        p_v^a:f_{i,j-1}\Longrightarrow f_{i,j},
                      \qquad 0\leq a\leq d_v\,.
\end{equation*}
\item For an incidence $(v,e)$ of rank $k$, counted from one, take two parallel three-generators
\begin{equation*}
       t_{v,e}^0,\ t_{v,e}^1:p_v^{k-1}\Longrightarrow p_v^k\,.
\end{equation*}
We call the incidence a slot. Its bit chooses one of the two three-generators.
\item Fix a subset $J\subseteq E(G)$. For each $e=vw\in J$ adjoin a four-generator
\begin{equation}\label{eq:edge}
 A_e:\ t_{v,e}^0\comp i t_{w,e}^0
             \ \Longrightarrow\ t_{v,e}^1\comp i t_{w,e}^1\,.
\end{equation}
For transverse edges use level $i=0$ and order the factors from left to right. For vertical edges use level $i=1$ and increasing row order. The slots for edges outside $J$ remain in the three-skeleton.
\end{enumerate}
These products are defined without inserting any identity factor. The array indexes the generators and imposes no relations. Lemma~\ref{lem:normal} below will also show that the resulting strict category is finite.

Let $\Gamma_J$ be the directed graph with vertex set $J$. Whenever two edges have a common position, draw an arrow from the earlier to the later edge in the order at that position. Use every such comparison, even when an edge outside $J$ lies between them. Two transverse edges \emph{cross} if they join the same pair of columns and their endpoints occur in strictly opposite row orders in those columns.

\begin{theorem}[Order criterion for arrays]\label{th:grid}
The array is a homotopy polygraph if and only if $\Gamma_J$ is acyclic and no two transverse edges in $J$ cross. A crossing gives a nongenerating four-arrow $w$ with $D(w)\simeq S^1$. A shortest directed cycle of length $\ell$ gives one with $D(w)\simeq S^{\ell-2}$.
\end{theorem}

\subsection{Strict normal forms}
A one-arrow traverses a consecutive interval of columns, with one row index in each column. Write $a,b$ for the row vectors of parallel one-arrows. A two-arrow from $a$ to $b$ requires $a\leq b$ coordinatewise. It uses the positions
\begin{equation*}
                 I=\{(i,j):a_i<j\leq b_i\}\,.
\end{equation*}
It assigns a label $p_v^{h_v}$ to each $v\in I$. A three-arrow between label vectors $h,k$ requires $h\leq k$ and assigns one bit to each slot in
\begin{equation*}
       T=\{(v,e):v\in I,\quad h_v<\operatorname{rank}_v(e)\leq k_v\}\,.
\end{equation*}
An empty interval at any of these levels represents the corresponding identity.

\begin{lemma}\label{lem:normal}
The lists above are unique normal forms through dimension three. Given the initial bits on $T$, a four-arrow is specified by a subset $S\subseteq J$ such that each edge in $S$ has both slots in $T$ with initial bits $00$. It changes exactly these pairs to $11$. Every such choice gives a unique arrow.
\end{lemma}

\begin{proof}
\emph{The first three dimensions.}
A two-arrow is a level-zero product over columns of level-one products along the rows. For a three-arrow replace each position by its level-two string of bits. Composition at level zero concatenates columns, at level one it joins the row intervals in each column, and at level two it joins the slot intervals at each position. These formulas define strict operations on lists. Conversely, forming the indicated products in the free category respects the formulas by interchange with identity padding. The two constructions are inverse.

\emph{The category of lists.}
For fixed $h\leq k$ the objects in the innermost hom are bit assignments on $T$. Call a pair available if its edge belongs to $J$ and both slots belong to $T$. No two pairs share a slot. For each available pair take the four-element poset on $00,01,10,11$ with sole strict relation $00<11$. Take a discrete two-element poset for each unpaired slot. Their product defines the innermost hom of the proposed category.

Concatenation of lower lists preserves each available pair and takes unions of changes. At level three one composes successive changes. The lower operations and thinness of the innermost hom imply the strict laws, so evaluation defines a functor from the free category to the lists. We prove that every allowed arrow lifts uniquely.

Interchange with level three separates any expression into single changes. In a product at level $i<3$, first perform the changes in the left factor with the right factor held fixed, then those in the right factor with the left held fixed. It remains to lift one change uniquely and show that two successive changes commute.

\emph{Lifting one change.}
Fix an edge $e$ to be changed. Combine its two slots into a block and keep the other slots as singletons. The orders of the slots at each position induce an acyclic order on the blocks, since we have identified just two elements from distinct chains. A linear extension prescribes successive level-two layers. Put $A_e$ in the layer of its block and the identity on the specified three-generator in each singleton layer. Fill unused positions with identities on their current two-arrow labels. A vertical block occupies consecutive rows, and a transverse block occupies one row in each of two adjacent columns. In the latter case the two columns have independent prefixes and suffixes around the designated rows.

To see that this construction exhausts all lifts, follow the unique occurrence of $A_e$ in any expression for a single change. Replace each unchanged factor by its lower normal form. Every level-three product along the path to the root now composes with a unit. For $i=0,1$, use
\begin{equation*}
  (P\comp2 Q)\comp i(R\comp2 S)
       =(P\comp i R)\comp2(Q\comp i S)\,.
\end{equation*}
Inserting level-two units in the other factor lets us vary the factors successively. Inductively we obtain layers with just one active block and all other entries of dimension at most two.

Within a layer, a singleton or a vertical block has a forced prefix and suffix in its column. Split off the other columns by distributing level-one composition over the columns. For a transverse block keep its two columns together. Along the path from the block to the root of this layer, a level-zero product can only add exterior columns. A level-one product extends the prefixes or suffixes column by column, by interchange. This proves by induction that the padded layer is determined by its block and its current labels. Its order relative to other layers respects the slot orders, so the expression arises from a linear extension.

Any two linear extensions differ by swaps of adjacent incomparable blocks. Such blocks occupy disjoint positions. For two singletons, cut between their columns or between their rows. For a singleton and an edge block, cut off the singleton's column if it lies outside the columns of the edge. Otherwise the singleton lies strictly before or after the edge in their common column. Cut on that side of the edge. If the edge is transverse, cut on the same side of its endpoint in the other column, possibly at a different row index. In each case both blocks now occur in a common expression using levels zero and one, with identities elsewhere. Interchange with level two swaps the layers, proving uniqueness of the lift.

\emph{Commuting two changes.}
Combine the slots of each of two distinct changes into a block, leaving the other slots separate. A cycle would have to pass from one block to the other and back along two different common positions. Distinct edges of a simple graph share at most one position. Fix a linear extension of this acyclic order. In its level-two layers place the two changes and identities on the other slots at their current values. Interchanging levels two and three gives both orders of execution. By uniqueness for a single change, the four sides of this square are the prescribed steps.

Each remaining change in $S$ is available after any of the others, since their slots are disjoint. Lifting one at a time gives existence, and adjacent transpositions give uniqueness. Only two pairs need to be combined at any one time.
\end{proof}

\Needspace{13\baselineskip}
\subsection{The four orders of a rectangle}
Fix a four-arrow $w$ with nonempty change set $S$. The four posets below record the constraints on the cuts. For each identification impose both inequalities, take the transitive closure and pass to the associated poset by identifying $x$ and $y$ whenever $x\leq y\leq x$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Initial order & Identifications for $e\in S$\\
\midrule
$Q_0$ & Chain of columns traversed & Columns joined by a transverse $e$\\
$Q_1$ & Row chains in $I$, one per column & The two positions of $e$\\
$Q_2$ & Slot chains in $T$, one per position & The two slots of $e$\\
$Q_3$ & Discrete set of changes $S$ & None\\
\bottomrule
\end{tabular}
\end{center}
\noindent For a nonempty poset $Q$, let $L(Q)$ be the order complex of the poset $\mathcal I^*(Q)$ of nonempty proper order ideals. We include the empty face, so a complex with only that face is a unit for simplicial join.

\begin{lemma}\label{lem:join}
The category $\subd^\circ(w)$ is the face poset of the nonempty faces of
\begin{equation*}
                      L(Q_0)*L(Q_1)*L(Q_2)*L(Q_3)\,.
\end{equation*}
If some $Q_i$ has two distinct comparable elements, then $D(w)$ is contractible. Otherwise the join is a sphere of dimension $\sum_{i=0}^3(|Q_i|-1)-1$, with dimension $-1$ denoting the empty case.
\end{lemma}
\begin{proof}
For each $i=0,\ldots,3$ a nondegenerate rectangle with total $w$ determines a surjective order-preserving map
\begin{equation*}
\lambda_i:Q_i\longrightarrow\{1,\ldots,m_{i+1}\}\,.
\end{equation*}
The maps record, in order, the layers of columns, positions, slots and changes. Outer cuts split the column chain into intervals. Within each column the second cuts split the row list, and within each position the third cuts split the slot list. An entry with its earlier coordinates fixed occurs once at its own level, independently of later coordinates, since the higher arrows have parallel boundaries. A change occurs in just one unit box, so its two slots must agree in all three earlier coordinates. Its fourth coordinate specifies when it occurs. These are exactly the identifications defining the $Q_i$. Local segments may be empty, but an empty layer across the whole rectangle would be a degeneracy.

Conversely choose the four maps independently. In each unit box restrict the three lower lists to the corresponding column, row and slot layers. Start with the specified bits, updated by all changes in earlier fourth layers. Perform the changes assigned to this box. Each prescribed pair is present together, so Lemma~\ref{lem:normal} gives a unique local arrow, even for several changes in one box. Empty segments give identities at their current states. Adjacent boxes agree at the cut of the corresponding list in the first three directions and on the updated bits in the fourth. Thus they determine a rectangle by the strict Segal conditions. Surjectivity in every direction is precisely global nondegeneracy.

A surjection to $m$ levels is equivalent to the chain of $m-1$ proper initial ideals cut out by the levels. Active restriction merges consecutive layers, deleting the corresponding ideals. Since the assignments are surjective, the remaining ideals determine the injection of cut positions uniquely. The four empty chains give the initial presentation, so removing it gives the asserted face poset.

If $Q$ has a comparison, choose a minimal $z$ with a strict successor. The order map $I\mapsto I\cup\{z\}$ preserves properness since $Q\setminus\{z\}$ is not an ideal. It dominates the identity and retracts onto the ideals containing $z$, which have least element $\{z\}$. This contracts $L(Q)$. For an antichain $L(Q)$ is the subdivided boundary of the simplex on $Q$. The dimension follows by taking joins, since the order complex of the nonempty face poset is the barycentric subdivision.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:grid}]
\emph{Lower stages.}
Through dimension three the list description and the cut argument apply with only the corresponding initial directions and no identifications. For a nongenerator, either the column chain has at least two entries, or there is a single column with at least two rows, or there is one position with at least two slots. One factor therefore has a comparison. Theorem~\ref{th:criterion} proves pasting at each lower stage.

\emph{Sufficiency.}
Suppose $\Gamma_J$ is acyclic and there are no crossings. Let $w$ be a four-arrow for which all four posets are antichains. After pairing the slots of $S$ in $Q_2$, no directed cycle of strict slot comparisons can occur. Such a cycle would have to pass through at least two paired blocks, since the unpaired chains are disjoint and the ends of one pair lie at different positions. Suppressing intervening singletons would give a directed closed walk in $\Gamma_J$. Thus no further slots are identified, each position has at most one slot in $T$, and $S$ is a matching.

In $Q_1$ contract each matched vertical pair to a single entry in its column. By the matching property, no such entry belongs to a transverse pair. Insert the columns from left to right. The matched transverse entries of a new chain are identified with a subchain of the previous column in the same order, since there are no crossings. This creates no further identifications. Indeed, extend a linear extension of the preceding columns by inserting the unused entries of the new chain in the prescribed gaps. Thus each contracted column chain embeds in $Q_1$.

Each occupied column therefore has a single contracted entry. In particular a transverse pair exhausts both its columns. The identifications in $Q_0$ are disjoint adjacent pairs, and the quotient of this chain is an antichain only for a single column or a single transverse pair. In the first case the nonempty change set requires one vertical pair. In either case the pair exhausts the positions, each with its designated slot. Hence $w$ is the generator~\eqref{eq:edge}. Lemma~\ref{lem:join} and Theorem~\ref{th:criterion} prove sufficiency.

\emph{A crossing.}
Use the two columns of a crossing pair. In each column include the interval between its two endpoints, retaining only the designated slot at each endpoint and an empty slot interval elsewhere. Start with zero bits and change both pairs. In $Q_1$ the opposite row orders identify the two paired classes and all intervening rows. Thus $Q_0,Q_1$ are singletons, and $Q_2,Q_3$ are two-element antichains. Lemma~\ref{lem:join} gives $S^1$.

\emph{A directed cycle.}
Take as $S$ the vertices of a shortest directed cycle of length $\ell$ in $\Gamma_J$, viewed as edges of $G$. Use the smallest column interval containing these edges. In each column take the smallest row interval containing their endpoints, and at each endpoint the smallest slot interval containing their incidences. Take empty slot intervals at all other positions. Set all initial bits to zero and change exactly $S$. Lemma~\ref{lem:normal} supplies the arrow. The edges in $S$ form a connected subgraph, so their identifications collapse the columns in $Q_0$ and the positions in $Q_1$, including all intervening rows. In $Q_2$ the directed cycle identifies all paired slots, hence also the slots between them. Only $Q_3$ remains, an $\ell$-element antichain. Thus $D(w)\simeq S^{\ell-2}$. Both constructions give nongenerators, so Theorem~\ref{th:criterion} proves necessity.
\end{proof}

\begin{corollary}[Exact threshold]\label{cor:threshold}
If $J$ contains a crossing pair, the comparison passes the $t$-truncated test exactly for $t=0$. If there is no crossing and the shortest directed cycle has length $\ell$, it passes exactly for $t<\ell-2$. If neither obstruction occurs, all tests pass. In particular, arrays with only horizontal and vertical edges pass the $1$-truncated test.
\end{corollary}
\begin{proof}
If $D(w)$ is noncontractible for a nongenerator, all four posets are antichains. The sufficiency argument for the changes actually used in $w$ rules out $|S|=1$. When $|S|=2$, the two edges share at most one position, so the slot identifications create no cycle and $Q_2$ has at least two elements. The contributions of $Q_2$ and $Q_3$ to the sphere dimension give a lower bound of one. For $|S|\geq3$ the same bound follows from $Q_3$ alone. A crossing attains it.

Without crossings, $\Gamma_S$ must contain a directed cycle. The dimension is then at least $|S|-2\geq\ell-2$, with equality attained by the shortest-cycle construction. A sphere of positive dimension $q$ has contractible $t$-truncation exactly when $t<q$. Theorem~\ref{th:trunc} gives the stated thresholds.

For horizontal and vertical edges the grid is triangle-free. Three pairwise incident edges must therefore meet at one vertex, where the local order is total. This excludes directed triangles. Two-cycles are impossible for a simple graph with a single order at each position. Hence $\ell\geq4$ whenever a cycle exists.
\end{proof}

\Needspace{13\baselineskip}
\subsection{A crossing of two generators}\label{sec:cross}
Use two rows and two columns with edges $A=ad$ and $B=bc$, as in Figure~\ref{fig:cross}. Each position $x$ has a single slot with three-generators $t_x^\eps:p_x^0\Rightarrow p_x^1$. The columns are adjacent, so both level-zero products exist despite the different row indices.
\begin{figure}[htbp]
\centering
\begin{minipage}{.34\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
\foreach \xx/\yy/\name in {0/2/a,0/0/b,2.65/2/c,2.65/0/d}
 \node[circle,draw=ink,text=ink,fill=ink!4,minimum size=7mm] (\name) at (\xx,\yy) {$\name$};
\draw[gray,densely dotted] (a)--(b) (c)--(d);
\draw[ink] (a)--node[pos=.27,above right]{$A$}(d);
\draw[rust,preaction={draw=white,line width=4pt}] (b)--node[pos=.27,below right]{$B$}(c);
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.61\linewidth}
\begin{equation*}
\begin{aligned}
 A &: t_a^0\comp0 t_d^0\ \Longrightarrow\ t_a^1\comp0 t_d^1,\\
 B &: t_b^0\comp0 t_c^0\ \Longrightarrow\ t_b^1\comp0 t_c^1.
\end{aligned}
\end{equation*}
\end{minipage}
\caption{The row orders are $a<b$ and $c<d$. The two pairs cross between the columns. Only the four labelled vertices are positions.}\label{fig:cross}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:cross}]
Counting the generators gives $(3,6,8,8,2)$. There is a unique total $w$ using both changes, since they exhaust all four positions and slots and force the initial bits to be zero. A column cut separates both pairs. A row cut separating the changes would put $A$ before $B$ on the left and $B$ before $A$ on the right. The first two orders are therefore singletons. The slot and change orders are both discrete pairs. Either pair can come first in each of the two remaining directions, and every choice in one direction refines jointly with either choice in the other. Thus
\begin{equation*}
D(w)\simeq S^0*S^0\simeq S^1\,.
\end{equation*}
All other new nongenerators have contractible presentation spaces by the one-edge case of Theorem~\ref{th:grid}. The weight of $w$ is uniquely maximal, since it alone uses two changes. Formula~\eqref{eq:cofib} at the last step gives the cofiber $S^6$. The lower skeleton is a homotopy polygraph, so the groupoidification of the proposed homotopy pushout has a CW model of dimension at most four. The long exact sequence now gives $H_6(\BK C_4;\mathbb Z)\cong\mathbb Z$.

Here $T=X$ in the necessity proof, so the intermediate object $H$ itself is a complete four-fold Segal space. Its fibre is a circle over the unsubdivided $w$ and its degeneracies and is contractible elsewhere. In particular the four-cell spaces over fixed boundaries are $1$-types, and the canonical labelling $K\to H$ does not extend across $X$. Viewing $H$ as an $(\infty,5)$-category with invertible five-arrows gives the required test object. Its five-cell spaces are path spaces in those $1$-types and are therefore $0$-truncated.
\end{proof}

\Needspace{13\baselineskip}
\subsection{The two-column perimeter}
Take only the perimeter edges of two columns with $r\geq2$ rows. Orient the perimeter cyclically and order the two edges at each vertex with the incoming edge first. Thus $d_v=2$ at every position. In the square of Figure~\ref{fig:four}, write $u_x^\eps$ and $v_x^\eps$ for the three-generators in the first and second slots at $x$.

\begin{figure}[htbp]
\centering
\begin{minipage}{.40\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,thick]
\foreach \xx/\yy/\name in {0/2/p,2.65/2/q,2.65/0/r,0/0/s}
 \node[circle,draw=ink,text=ink,fill=ink!4,minimum size=7mm] (\name) at (\xx,\yy) {$\name$};
\draw[->,rust] (p) -- node[above] {$A$} (q);
\draw[->,rust] (q) -- node[right] {$B$} (r);
\draw[->,rust] (r) -- node[below] {$C$} (s);
\draw[->,rust] (s) -- node[left] {$D$} (p);
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.55\linewidth}
\begin{equation*}
\begin{array}{c|c}
  \text{generator}&\text{side for bit }\eps\\ \hline
 A&v_p^\eps\comp0 u_q^\eps\\
 B&v_q^\eps\comp1 u_r^\eps\\
 C&u_s^\eps\comp0 v_r^\eps\\
 D&u_p^\eps\comp1 v_s^\eps
\end{array}
\end{equation*}
\end{minipage}
\caption{The incoming edge precedes the outgoing edge at each vertex. The four local comparisons are $D<A$, $A<B$, $B<C$ and $C<D$. The table gives the factors in spatial order, with $\eps=0$ for the source and $\eps=1$ for the target.}\label{fig:four}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:second}]
For any local orders $\Gamma_{E(G)}$ is an orientation of a cycle of length $2r$, and there are no crossings. By Theorem~\ref{th:grid} the comparison fails exactly when the whole perimeter is directed cyclically. Every proper subset of the top generators gives an acyclic graph.

For a cyclic orientation there is exactly one arrow $w$ using every change. All columns, rows, slots and initial bits are forced, and this is the only total of top count $2r$. The directed-cycle calculation gives
\begin{equation*}
 D(w)\simeq S^{2r-2}\,.
\end{equation*}
For every other nongenerating total, the graph on its own changes is acyclic, so its proper presentation space is contractible. The last step of the filtration therefore has cofiber $S^{4+(2r-2)+1}=S^{2r+3}$ after realization, by~\eqref{eq:cofib}. As in the crossing example, the lower stages give the expected homotopy pushout a CW model of dimension at most four after groupoidification. The cofiber sequence gives the asserted integral homology. The same calculation applies when completing any proper subpresentation, even when just the last generator remains to be attached.
\end{proof}

\begin{corollary}\label{cor:euler}
For the cyclic two-column family the Euler characteristics of the lower skeleton, expected top attachment and strict category are respectively
\begin{equation*}
 1-4r,\qquad 1-2r,\qquad -2r\,.
\end{equation*}
\end{corollary}
\begin{proof}
The successive generator counts are $3,2(r+1),6r,8r,2r$. Their alternating sums through dimensions three and four give the first two values. The cofiber sphere has reduced Euler characteristic $-1$, giving the third.
\end{proof}

\section{Euler characteristics of the two squares}\label{sec:check}

The normal forms give a second calculation for the two smallest arrays. It uses no localization. Let the objects of a finite enriched category be partially ordered, with nonempty homs only from $a$ to $b$ for $a\leq b$ and only identity endomorphisms. Suppose the realized homs are finite CW complexes. In a linear extension of the order the matrix $Z_{ab}=\chi(\BK\operatorname{Hom}(a,b))$ is unitriangular. The Euler characteristic of the bar is
\begin{equation}\label{eq:euler}
\chi=\sum_{a,b}(Z^{-1})_{ab}
=\sum_{s\geq0}\ \sum_{a_0<\cdots<a_s}(-1)^s
                       \prod_{j=1}^s Z_{a_{j-1}a_j}\,.
\end{equation}
Indeed, expanding $Z^{-1}$ in powers of $-(Z-1)$ gives the right-hand side, which counts nondegenerate outer simplices weighted by the Euler characteristics of their labels. All the categories used below have this form by the normal forms and the coordinatewise orders on their objects. For computation, the column sums $u_b=\sum_a(Z^{-1})_{ab}$ satisfy
\begin{equation}\label{eq:rec}
 u_b=1-\sum_{a<b}u_a Z_{ab},\qquad \chi=\sum_b u_b\,,
\end{equation}
by multiplying the row vector of column sums by $Z$.

\paragraph{The cyclic square.}
Fix parallel one-arrows with position set $I$. The next objects are the vectors $h\in\{0,1,2\}^I$. For $h\leq k$ let $T$ be the slot interval of Lemma~\ref{lem:normal}. Put $b=|T|$ and let $e$ count the edges in $J$ with both slots in $T$. The innermost hom has Euler characteristic
\begin{equation*}
 3^e 2^{b-2e}\,.
\end{equation*}
Each available pair gives an interval and two isolated points. Each remaining slot has two choices. For example, at one position the strict upper triangular entries are $2,4,2$ in row order. The column sums from~\eqref{eq:rec} are $1,-1,-1$, with sum $-1$. Applying the same recurrence to the label vectors with all four edges enabled gives
\begin{equation*}
\begin{array}{c@{\quad}rrrrrr}\toprule
 I&\varnothing&\text{singleton}&\text{adjacent pair}&
\text{opposite pair}&\text{triple}&\text{square}\\ \midrule
\chi&1&-1&2&1&-3&6
\\ \bottomrule\end{array}
\end{equation*}
For fixed one-arrows the entry in the row-vector matrix is the value in the preceding array for their intervening positions. In the order $0,1,2$ in each coordinate, the resulting inverse column sums are
\begin{equation*}
 (1,2,1)\quad\text{in one column},\qquad
 \begin{pmatrix}1&2&1\\2&3&2\\1&2&1\end{pmatrix}
  \quad\text{in two columns}\,.
\end{equation*}
Summing gives $(4,4,15)$ for the $01,12,02$ homs. Without top generators the corresponding triple is $(5,5,25)$. Applying~\eqref{eq:euler} to the three outer objects gives
\begin{equation*}
\chi(\BK C_4)=3-4-4-15+4\cdot4=-4,\qquad
 \chi(\BK C_3)=3-5-5-25+5\cdot5=-7\,.
\end{equation*}
Four homotopy attachments of $4$-globes would instead give $-7+4=-3$. The discrepancy is $-1$, as predicted by Corollary~\ref{cor:euler}.

\paragraph{The crossing square.}
Each position now has one slot. An unpaired position contributes a category of two parallel arrows, of Euler characteristic zero. A whole enabled pair contributes a square with four edge weights $2$ and diagonal weight $3$, hence Euler characteristic $4-4\cdot2-3+2\cdot4=1$. Distinct pairs give independent factors. The label-stage Euler characteristic is therefore one if the position set is a union of whole enabled pairs, and zero otherwise.

The three hom values are $(3,3,9)$ before either attachment, $(3,3,8)$ after one, and $(3,3,6)$ after both. Hence the final Euler characteristic is $3-3-3-6+9=0$, whereas the homotopy pushout would give $-3+2=-1$.

\paragraph{Finite computations.}
The accompanying Python script \texttt{anc/verify\_pasting.py} implements~\eqref{eq:rec} with integer arithmetic. For the perimeter it runs over the $16$ choices of local orders and the $16$ subsets of edges. Only the two cyclic orders with all edges enabled give a discrepancy. It also computes all four subpresentations of the crossing. Starting from the four cut orders, it enumerates the simplices of the nerves of proper presentations and reduces their boundary matrices over $\mathbb Q$. For the exceptional totals the simplex counts and ordinary Betti numbers, starting in degree zero, are
\begin{equation*}
\begin{array}{lcc}
\toprule
 & (f_i) & (\beta_i)\\
\midrule
\text{Crossing} & (8,8) & (1,1)\\
\text{Cyclic perimeter} & (74,216,144) & (1,0,1)\\
\bottomrule
\end{array}
\end{equation*}
These computations use the normal forms and check the two examples independently of the general homotopy-type calculation.

\section{Regularity and weak units}\label{sec:scope}

\paragraph{Spherical boundaries.}
For a positive polygraph to be regular, its generating plexes must have spherical boundary~\cite[Sections 2.4.1--2.4.2]{Henry}. In the overlapping example the two one-dimensional paths of a whiskered side share the unchanged wire. In a level-zero product of two three-globes, the one-source and one-target share the intermediate vertex in addition to their endpoints. In a level-one product, the two-source and two-target share an intermediate one-arrow outside their common outer one-boundary. In each case two $k$-faces meet outside their prescribed common boundary. The map from their union along that boundary into the next face fails to be injective. Here $k=1$ for the shared wire and the level-zero product, and $k=2$ for the level-one product. The counterexamples thus leave the regular case of~\cite[Comment 3.40]{Chanavat} undecided.

\paragraph{Labels in dimension five.}
The four-dimensional construction of~\cite{Sun} uses a three-dimensional pasting theorem with full two-dimensional sides. The unchanged wire in Section~\ref{sec:sphere} violates that hypothesis. The arrays exhibit a different obstruction to an analogous construction one dimension higher. All their generating sides use only generators of the required dimension, yet a family of changes that commute pairwise need not admit simultaneous cuts.

Consider a free resolution of the strict crossing array of Section~\ref{sec:cross}, viewed with identities above dimension four. Suppose the four-skeleton of the resolution is positive. Assume also that in dimensions zero through four each named generator of the array admits a generating lift over the boundary built from the previously chosen lifts. These lifts are distinct because their images are distinct, and their boundaries involve only the chosen lifts. They therefore give a boundary-closed copy of the array. By Corollary~\ref{cor:inherit}, the full four-dimensional attachment of the resolution inherits the obstruction.

To identify the relevant tests, consider an $(\infty,5)$-category with $0$-truncated five-cell spaces over fixed boundaries. In its four-dimensional core the space of four-cells over a fixed three-boundary is a $1$-type. Its path spaces are the unions of the equivalence components of the corresponding five-cell spaces. Conversely, an $(\infty,4)$-category meeting the $1$-truncated test condition becomes such a five-dimensional target by allowing only invertible five-arrows. The adjunction between inclusion and the higher core identifies the two mapping-space tests.

By Theorem~\ref{th:trunc}, pasting against these targets requires exactly that each relevant space of proper presentations be nonempty, connected and simply connected. The cyclic perimeter meets this condition for every $r\geq2$ by Corollary~\ref{cor:threshold}. The crossing fails it.

For each resolution satisfying the two hypotheses above, the necessity proof supplies a coherent labelling of its four-dimensional attachment that does not extend. This prevents an argument based on extending arbitrary labels. Whether specially chosen labels or a different resolution suffice for weak-unit strictification in dimension five remains open here.

\begingroup
\raggedright
\printbibliography
\endgroup
\end{document}